\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=2.3cm]{geometry}
\usepackage{booktabs}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\lab}[1]{\textup{\textbf{[#1]}}}
\title{The ordered $2\times2$ corner pattern: a removal exponent\\ of at least $9/2$, and other partial results}
\author{David Niedbala Giraudin\\ \small Independent researcher, France}
\date{20 November 2026}
\begin{document}
\maketitle

\begin{abstract}
Let $P=\begin{pmatrix}1&0\\1&1\end{pmatrix}$. An ordered induced copy of $P$ in a binary matrix is given by rows $i<j$ and columns $c<d$ with entries $(1,0)$ in row $i$ and $(1,1)$ in row $j$. Whether $P$ admits a polynomial removal lemma is, to our knowledge, open; it is the last open $2\times2$ case. This note does not settle it and records partial results. Main result: for every $q\ge2$ we construct a square binary matrix of side $n=6q^3$, with exactly $n/6$ copies of $P$, each on a pair of adjacent rows, these pairs being disjoint, whose distance to $P$-freeness is exactly $(n/6)^{4/3}+n/6$ entry changes; consequently any removal exponent for $P$ is at least $9/2$. Further results: (1) if the columns are split into $m$ consecutive intervals on each of which the matrix is $P$-free, and any two rows can be made $P$-free by deleting at most $K$ columns, then the $n\times n$ matrix is within $6m\,n^{3/2}\sqrt K+3mn$ entry changes of a $P$-free matrix; (2) two explicit families show that no bound of the form $CK$ per row, or $CKn$ in total, holds with an absolute constant, even for two intervals; (3) for matrices made of two interleaved ``staircase'' classes we give a repair with at most $4K$ changes per row; (4) the block-repair lemma used by Lupini for the $2\times2$ identity has no direct analogue for $P$; (5) for matrices in which every copy uses two adjacent rows, we give two safe repair moves and a matrix with a single copy at linear distance from $P$-freeness. Statements are labelled \lab{proved}, \lab{computed} or \lab{open}. The results are established facts whose novelty has not been verified. The note was prepared with an AI model; the proofs were examined by independent AI reviews and by computation, and nothing has been checked by a third party.
\end{abstract}

\section{Setting}

The general polynomial removal question for ordered binary matrices is surveyed in \cite{GS}; \cite{AB} proves it for finite families closed under row permutations, and a weak form (a small set of entries meeting all copies) for every single pattern.

Matrices are binary; rows are numbered from top to bottom and columns from left to right. A row is identified with the set of its columns containing a $1$. For a matrix $M$, $D(M)$ is the minimum number of entry changes (in either direction) producing a $P$-free matrix.

\begin{lemma}\lab{proved}\label{lem:basic}
A matrix is $P$-free if and only if, for all rows $x<y$, the set $x\cap y$ is a final segment of $y$ (every column of $y$ to the right of a common column is common). Equivalently: for every column $c$, the rows containing $c$, read from top to bottom and restricted to the columns to the right of $c$, are decreasing for inclusion.
\end{lemma}
\begin{proof}
A copy is a pair of rows $x<y$ containing $c$ together with a column $d>c$ in $y$ and not in $x$.
\end{proof}

\begin{definition}
For rows $x<y$, $d(x,y)$ is the minimum number of columns whose deletion makes the pair $P$-free.
\end{definition}

\begin{lemma}[cut formula]\lab{proved}\label{lem:cut}
For rows $x<y$ with $a$ common columns,
\[
d(x,y)=\min_{\Pi}\Bigl(\#\{\text{common columns}\le\Pi\}+\#\{\text{columns of $y$ not in $x$, to the right of }\Pi\}\Bigr),
\]
the minimum being over cut positions $\Pi$. Moreover the set of common columns differs from the set of the last $a$ ones of $y$ in at most $2d(x,y)$ columns.
\end{lemma}
\begin{proof}
The copies of the pair are the edges of the bipartite graph joining a common column $c$ to a column $d>c$ of $y\setminus x$; $d(x,y)$ is its minimum vertex cover. Given a cover, let $\Pi$ be just to the left of the leftmost common column not in the cover: the cover contains all common columns left of $\Pi$ and all columns of $y\setminus x$ right of $\Pi$. For an optimal cut, let $e$ and $h$ be the two numbers. To the right of $\Pi$, $y$ has $a-e$ common columns and $h$ others. If $h\le e$, the last $a$ ones of $y$ are these $a-e+h$ columns and $e-h$ more, and the symmetric difference has at most $2e$ elements. If $h>e$, the last $a$ ones of $y$ all lie to the right of $\Pi$ and the difference has at most $2h$ elements.
\end{proof}

\noindent\lab{computed} Both assertions were checked on $300\,000$ random pairs of rows.

\section{Gluing consecutive intervals}

\begin{theorem}[gluing $m$ intervals]\lab{proved}\label{thm:glue}
Let $M$ have $n$ rows and $W$ columns, the columns being partitioned into $m$ consecutive intervals $I_1,\dots,I_m$ such that each restriction $M|_{I_j}$ is $P$-free. Suppose $d(x,y)\le K$ for all pairs of rows, with $K\ge1$, and put $s=\lceil2\sqrt{KW}\,\rceil$. Then $M$ can be made $P$-free by deleting fewer than $3ms$ ones in each row. In particular
\[
D(M)<3mns\le 6m\,n\sqrt{KW}+3mn .
\]
\end{theorem}

\begin{proof}
If $K>W$ then $s>2W$ and deleting all ones costs at most $W<s$ per row; so assume $K\le W$. For a finite set $E$ of columns let $\mathrm{tr}(E)$ be $E$ without its $s$ largest elements. Say that rows $x<y$ are \emph{linked through $I_i$} if $\mathrm{tr}(x\cap I_i)\cap\mathrm{tr}(y\cap I_i)\neq\emptyset$. Since $M|_{I_i}$ is $P$-free, the common columns in $I_i$ form a final segment of $y\cap I_i$; a common column that is not among the last $s$ of $y\cap I_i$ therefore forces more than $s$ common columns in $I_i$. Let $\mathrm{Anc}_{<j}(y)$ be the set of rows reached from $y$ by going up through links of indices $<j$, step by step. Define
\[
Q^{(j)}_y=(y\cap I_j)\cap\bigcap_{z\in\mathrm{Anc}_{<j}(y)}(z\cap I_j),\qquad N_y\cap I_j=\mathrm{tr}\bigl(Q^{(j)}_y\bigr).
\]

\emph{$N$ is $P$-free.} Inside $I_j$: for $z$ above $y$, $(y\cap I_j)\setminus z$ is an initial segment of $y\cap I_j$, so $Q^{(j)}_y$ is $y\cap I_j$ minus an initial segment. Removing initial segments keeps $P$-freeness: if $d<d'$ are kept in $y$ and $d$ is kept in $x$, then $d'\in x$ (final segment) and $d'$ is to the right of $d$, hence kept in $x$. Removing the last $s$ ones of every row also keeps $P$-freeness: if $c<d$ with $c$ common, $d$ kept in $y$ and removed from $x$, then $y$ has at least $s$ ones after $d$, all in $x$, so $d$ is not among the last $s$ ones of $x$. Across intervals: if $x<y$ share a column of $I_i$ in $N$, they are linked through $I_i$, because $\mathrm{tr}(Q)\subseteq\mathrm{tr}(E)$ whenever $Q\subseteq E$. For $j>i$ this gives $\mathrm{Anc}_{<j}(y)\supseteq\{x\}\cup\mathrm{Anc}_{<j}(x)$, hence $Q^{(j)}_y\subseteq Q^{(j)}_x$ and $\mathrm{tr}(Q^{(j)}_y)\subseteq\mathrm{tr}(Q^{(j)}_x)$ (an element with $s$ successors in $Q^{(j)}_y$ has $s$ successors in $Q^{(j)}_x$). So no copy has its common column in $I_i$ and its other column in $I_j$.

\emph{Cost in $I_j$.} At most $s$ for $\mathrm{tr}$, plus $\max_z|(y\cap I_j)\setminus z|$ over $z\in\mathrm{Anc}_{<j}(y)$ (the sets are nested initial segments). Let $a_{<j}(x,y)$ be the number of common columns to the left of $I_j$ and $p_j(x,y)$ the number of columns of $y\cap I_j$ not in $x$. Every column left of $I_j$ precedes every column of $I_j$, so $\min(a_{<j},p_j)\le d\le K$. Fix a path of links $y=z_0>z_1>\dots>z_H=z$. Extract $u_0=z_0$ and, while $u_i=z_t$ with $t<H$, let $u_{i+1}=z_{t'}$ where $t'>t$ is the largest index with $a_{<j}(z_{t'},z_t)>K$; it exists since $a_{<j}(z_{t+1},z_t)>s\ge K$. We reach $u_h=z$, and each hop has $p_j\le K$, so $|(y\cap I_j)\setminus z|\le hK$.

For $0\le i\le h-2$ let $S_i$ be the set of the last $s+1$ ones of $u_{i+1}$ in the interval of its next link on the path. If $i'\ge i+2$ then $u_{i'+1}$ is higher on the path than $u_{i+2}$, so $a_{<j}(u_{i'+1},u_{i+1})\le K$ by the choice of $u_{i+2}$, and $|S_i\cap S_{i'}|\le K$. Put $q=\lfloor s/K\rfloor$; since $W\ge K$ we have $s\ge2K$ and $q\ge s/(2K)$. If $\lfloor h/2\rfloor\ge q$, the sets $S_0,S_2,\dots,S_{2q-2}$ have a union of size at least
\[
\sum_{t=0}^{q-1}(s+1-tK)>qs-\frac{Kq^2}2\ge\frac{qs}2\ge\frac{s^2}{4K}\ge W,
\]
which is impossible. Hence $h\le2q-1$ and $hK<2s$. Altogether fewer than $ms+2(m-1)s<3ms$ deletions per row.
\end{proof}

\noindent\lab{computed} The construction was programmed. On $741\,891$ random matrices with $2$ to $5$ $P$-free intervals the output is always $P$-free; the parameter $s$ being drawn at random, in the $17\,492$ cases with $s\ge2K$ and $s^2\ge4KW$ the cost bounds hold.

\begin{remark}\label{rem:hops}
The counting step uses neither $P$-freeness nor the shape of the rows. \lab{proved} In any matrix with $W$ columns, if $z_0>\dots>z_H$ are rows such that consecutive ones share more than $s$ columns, with $s\ge2K$ and $s^2\ge4KW$, one can go from $z_0$ to $z_H$ in fewer than $2s/K$ hops along the sequence, each hop joining two rows that share more than $K$ columns.
\end{remark}

\begin{corollary}\lab{proved}
Call a matrix a \emph{staircase matrix} if its nonzero columns are partitioned into classes and every row, restricted to each class, is a final segment of that class. If the matrix has $n$ rows and $W$ columns, the classes form $R$ maximal runs of consecutive columns and $d\le K$ for all pairs of rows, with $K\ge1$, then $D<3Rn\lceil2\sqrt{KW}\,\rceil$.
\end{corollary}

\section{Two families limiting the gluing bounds}

\begin{proposition}[chain family]\lab{proved}\label{prop:chain}
Let $n_0\ge2$, $h\ge1$. Columns, from left to right: blocks $Q_{n_0},\dots,Q_1,Q_0$ of $h$ columns each (part $A$), then columns $e_{n_0},\dots,e_2$ (part $B$). The rows are $r_1,\dots,r_{n_0}$ from top to bottom, and $r_i$ consists of $Q_i$, $Q_{i-1}$ and the columns $e_j$ with $j\le i$. Then $M|_A$ and $M|_B$ are $P$-free, the matrix is a staircase matrix with $n_0+2$ classes, $d\le1$ for all pairs, and every $P$-free matrix differs from it in at least $\min(h/2,(n_0-1)/2)$ entries of some row.
\end{proposition}
\begin{proof}
Rows $r_i,r_j$ with $j\ge i+2$ share no column of $A$, and $r_i\cap B$ is a final segment of $r_j\cap B$. For $j=i+1$ the common columns in $A$ are those of $Q_i$, a final segment of $r_{i+1}\cap A$, and the only later column of $r_{i+1}$ missing from $r_i$ is $e_{i+1}$. Suppose a $P$-free matrix changes at most $t$ entries per row with $2t<h$. The modified rows $r_i',r_{i+1}'$ keep a common column in $Q_i$, to the left of all of $B$, so every column of $B$ in $r_{i+1}'$ is in $r_i'$. Hence the columns of $B$ in $r_{n_0}'$, at least $n_0-1-t$ of them, are in $r_1'$, which has at most $t$: $t\ge(n_0-1)/2$.
\end{proof}

\noindent\lab{computed} Exact values for $(n_0,h)=(3,2),(5,4),(7,6),(9,8)$: the minimum number of changes in the most modified row is $1,2,3,4$, and $D=2,6,12,18$. Consequently (take $h\ge n_0-1$, so that $K=1$ and $m=n_0+2$) a per-row bound of the form $g(m)K$ for staircase matrices with $m$ classes requires $g(m)\ge(m-3)/2$, and the per-row bound of order $\sqrt{KW}$ in Theorem~\ref{thm:glue} cannot be replaced by $CK$.

\begin{proposition}[sliding windows]\lab{proved}\label{prop:windows}
Let $L\ge16$ be even and $n\ge5L^{3/2}$. Rows are numbered $0,\dots,n-1$. Part $A$ has $n-1+L$ columns and row $i$ contains the $L$ consecutive columns $n-1-i,\dots,n-2-i+L$. Part $B$, to the right of $A$, consists of columns $e_T,\dots,e_1$ in this order, with $T=\lfloor(n-1)/(L-1)\rfloor$, and row $i$ contains $e_t$ for $t\le\lfloor i/(L-1)\rfloor$. Then $M|_A$ and $M|_B$ are $P$-free, $d\le1$ for all pairs, and $D\ge n\sqrt L/80$.
\end{proposition}
\begin{proof}
For $i<j$ the common columns in $A$ are the last $L-(j-i)$ columns of the window of $j$ (none if $j-i\ge L$) and $r_i\cap B$ is a final segment of $r_j\cap B$; a copy has its common column in $A$ and its other column among the at most one $e_t$ of $r_j\setminus r_i$ when $j-i\le L-1$. Let $N$ be $P$-free. If two rows of $N$ share a column in the zone of $A$, every column of $B$ of the lower one is in the upper one. Call a row \emph{bad} if $N$ changes at least $L/4$ of its entries in the zone of $A$. Two good rows at distance at most $L/2$ keep a common column in $A$. Fix a block of $S=4\lceil L^{3/2}\rceil$ consecutive rows. If it contains $L/2$ consecutive bad rows, or more than $S/2$ bad rows, it carries at least $L^2/8$ changes. Otherwise consecutive good rows are at distance at most $L/2$, the $B$-parts of the $r\ge S/2\ge2L^{3/2}$ good rows decrease from top to bottom in $N$, and for an index $t$ whose first row $t(L-1)$ lies in the block the column $e_t$ needs at least $\min(u_t,v_t)$ changes, where $u_t,v_t$ count the good rows before and from that row. Between the good rows of ranks $\lceil r/4\rceil$ and $\lfloor3r/4\rfloor$ there are at least $r/2-2$ rows, hence at least $\frac{r/2-2}{L-1}-1\ge\frac r{4L}$ indices $t$, each with $\min(u_t,v_t)\ge r/4$: at least $r^2/(16L)\ge L^2/4$ changes. Each block thus carries at least $L^2/8$ changes and there are at least $n/(2S)\ge n/(10L^{3/2})$ disjoint blocks.
\end{proof}

\noindent So no bound $D\le CKN$ ($N$ the larger side) holds for two $P$-free parts, even for intervals. When $n=5L^{3/2}$ this family has $d\le1$, fewer than $3n$ columns and $D\ge n^{4/3}/137$, against an upper bound of order $n^{3/2}$ from Theorem~\ref{thm:glue}.

\section{Staircase matrices}

For a staircase matrix with classes $S_1,\dots,S_m$, row $x$ is described by its starts $x_j\in S_j\cup\{\infty\}$: it contains the columns of $S_j$ at or after $x_j$.

\begin{lemma}[threshold criterion]\lab{proved}\label{lem:thr}
For a row $x$ and classes $i\ne j$ with $x_i<x_j$, let $\Delta^{ij}_x$ be the last column of $S_j$ strictly between $x_i$ and $x_j$ if there is one, and $-\infty$ otherwise; put $\Delta^{ij}_x=-\infty$ when $x_i\ge x_j$. The matrix is $P$-free if and only if, for every row $y$ and every pair of classes $\{i,j\}$, $\max(y_i,y_j)$ exceeds $\Delta^{ij}_x$ and $\Delta^{ji}_x$ for all rows $x<y$.
\end{lemma}
\begin{proof}
A copy uses two columns of different classes, with common column $c\ge\max(x_i,y_i)$ in $S_i$ and other column $d\in S_j$, $y_j\le d<x_j$, $c<d$. If $x_i<x_j$ and $\max(y_i,y_j)\le\Delta^{ij}_x$, then $c=\max(x_i,y_i)$ and $d=\Delta^{ij}_x$ form a copy. Conversely a copy gives $x_i\le c<d<x_j$, so $d\le\Delta^{ij}_x$, and $y_i\le c<d$, $y_j\le d$.
\end{proof}

\noindent\lab{computed} Compared with the direct test on $60\,000$ staircase matrices with $2$ to $5$ classes: no disagreement.

\begin{theorem}[two classes]\lab{proved}\label{thm:two}
Let $M$ be a staircase matrix with two classes and $d\le K$ for all pairs of rows, with $K\ge1$. Then $M$ can be made $P$-free by changing at most $4K$ entries in each row.
\end{theorem}
\begin{proof}
An empty row forms no copy and is left unchanged. For a nonempty row $x$ let $e_x<\lambda_x$ be its starts (with $\lambda_x=\infty$ if $x$ meets only one class), $E_x$, $L_x$ their classes, $G_x$ the set of columns of $L_x$ strictly between $e_x$ and $\lambda_x$, and $\Delta_x=\max G_x$. By Lemma~\ref{lem:thr} the matrix is $P$-free iff $\lambda_y>\max_{x<y}\Delta_x$ for all $y$.

\emph{Step 1 (each row separately).} If $|G_x|\le K$, lower $\lambda_x$ to the first column of $L_x$ after $e_x$. Otherwise lower $\lambda_x$ to the $K$-th largest column of $G_x$ and let $\theta_x$ be the $(K+1)$-th largest; if $[e_x,\theta_x)$ contains at most $K$ columns of $E_x$, raise $e_x$ to the first column of $E_x$ after $\theta_x$. Cost at most $2K$. Afterwards a row either has no column between its starts, or is \emph{heavy}: it has filled its $K$ top gap columns, its level is $\theta_x$, and $[e_x,\theta_x)$ contains more than $K$ columns of $E_x$.

\emph{Fact 1.} Let $x$ be heavy and $y$ an original row below $x$ whose start in $L_x$ is at most $\theta_x$. The column $\theta_x$ and the $K$ filled columns belong to $y$ and not to the original row $x$, and every common column of $E_x$ before $\theta_x$ is to their left; so there are at most $K$ such common columns. Hence $y$ starts after $e_x$ in $E_x$ and has at most $K$ columns of $E_x$ before $\theta_x$.

\emph{Step 2 (top to bottom).} Let $\Theta$ be the largest $\Delta$ among the final rows above $y$, attained by a row $x$, and $(i,j)=(E_x,L_x)$. If both starts of $y$ after Step~1 are at most $\Theta$: if the original start of $y$ in class $j$ is at most $\Theta$, raise the start of $y$ in class $i$ to the first column of that class after $\Theta$; otherwise raise the start in class $j$ to the first column of that class after $\Theta$.

\emph{Fact 2.} A row modified in Step~2 has one start at most $\Theta$ and the other equal to the first column of its class after $\Theta$; its gap columns are at most $\Theta$, so it does not raise the level. By induction the level is always attained by a heavy row not modified in Step~2, and Fact~1 applies to it and to original rows.

\emph{Cost of Step 2.} Step~1 lowers a start by at most $K$ columns of its class. In the first case Fact~1 gives at most $K$ columns of class $i$ between the original start of $y$ and $\Theta$, so at most $2K$ deletions. In the second case the start in class $j$ was above $\Theta$ originally and was lowered by at most $K$ columns: at most $K$ deletions. In the final matrix every row has a start above the level of the rows above it.
\end{proof}

\noindent\lab{computed} On $201\,318$ two-class matrices the output is always $P$-free and no row exceeds $4K$ (maximum observed $2K$). \lab{open} The same statement for $m\ge3$ interleaved classes with a bound $g(m)K$ per row; by Proposition~\ref{prop:chain}, $g(m)\ge(m-3)/2$.

\begin{theorem}[pivot reduction]\lab{proved}\label{thm:pivot}
Let $M$ be an $n\times n$ matrix with $d(x,y)\le k$ for all pairs of rows and let $s\ge1$ be an integer. There is a staircase matrix $N$ with $m\le n/s$ classes such that $|M\triangle N|\le n^2k/s+ns$ and $d_N(x,y)\le(2m+1)k$ for all pairs of rows.
\end{theorem}
\begin{proof}
Process the rows from bottom to top, keeping a set of classified columns. For the row $w$, let $S$ be the set of its ones in unclassified columns. If $|S|\ge s$, $w$ becomes a \emph{pivot} and $S$ a new class: every row $x$ above $w$ is replaced, on the columns of $S$, by the nearest final segment of $S$. Otherwise the ones of $w$ in $S$ are erased. When $w$ becomes a pivot, the entries of the columns of $S$ in the rows above $w$ are still those of $M$; since $w$ is identically $1$ on $S$, turning $x$ into a final segment of $S$ costs exactly the number of columns of $S$ to delete to make the pair $(x,w)$ $P$-free on $S$, at most $k$. There are at most $n/s$ pivots, hence at most $n^2k/s$ changes, and the erasures cost less than $s$ per row. A row below a pivot was processed before it, so its ones in the then unclassified columns were classified into another class or erased: it is zero on that class, and a column never classified is zero. For the distances, let $x<y$; delete the columns of a minimum set for the pair in $M$ and those where $x$ or $y$ was modified by a rounding: at most $k+2mk$ columns. On the remaining columns $N$ differs from $M$ only by erasures. An erasure in $y$ creates no copy of the pair. An erasure of the entry $(x,c)$ happens when $c$ is unclassified at the time of $x$; then the row $y$, processed earlier, is zero at $c$ in $N$. So every copy of the pair in $N$ on these columns is a copy in $M$.
\end{proof}

\begin{corollary}\lab{proved, conditional}
Suppose there are constants $C>0$ and $a\ge0$ such that every $n\times n$ staircase matrix with $m$ classes and $d\le K$ for all pairs satisfies $D\le C\,m^a\,n^{3/2}\sqrt K$. Then every $n\times n$ matrix with $d\le\kappa n$ for all pairs of rows, $0<\kappa\le1$, satisfies $D\le C'\kappa^{1/(2a+3)}n^2$.
\end{corollary}
\begin{proof}
If $\kappa n<1$ the matrix is $P$-free. Otherwise let $m=\lceil\kappa^{-1/(2a+3)}\rceil\le n$ and apply Theorem~\ref{thm:pivot} with $s=\lceil n/m\rceil$; the matrix obtained has at most $m$ classes, cost at most $\kappa mn^2+2n^2/m$ and pair distances at most $(2m+1)\kappa n$. The hypothesis adds $C\,m^an^{3/2}\sqrt{(2m+1)\kappa n}\le2C\,m^{a+1/2}\sqrt\kappa\,n^2$.
\end{proof}

\noindent By Theorem~\ref{thm:glue} the hypothesis of the corollary holds, with $a=1$, when the classes are intervals of columns. \lab{open} It is not known for interleaved classes. The step from the conclusion of the corollary to a polynomial removal lemma for $P$ is not treated in this note.

\section{The row-block method does not transfer directly}

Lupini \cite{L} proved polynomial removal for the ordered $2\times2$ identity. His short-span estimate keeps blocks of consecutive rows separated by zeroed rows, observes that a column pair is \emph{mixed} in at most one block, and repairs a block of $m$ rows with $Q$ mixed pairs at cost at most $2m\sqrt{2Q}$ by rows that are lattice polynomials of the rows of the block, which preserves compatibility between blocks. Write $x\,R\,y$ if the row $x$ placed above the row $y$ forms no copy of $P$.

\begin{lemma}\lab{proved}\label{lem:lattice}
For fixed $y$, $\{x: x\,R\,y\}$ is closed under coordinatewise minimum and maximum. For fixed $x$, $\{y: x\,R\,y\}$ is closed under coordinatewise minimum and under passing to a smaller row, but not under maximum.
\end{lemma}
\begin{proof}
For fixed $y$ the condition is $x_c\le x_d$ for all $c<d$ with $y_c=y_d=1$. For fixed $x$ it is ``$y_c$ and $y_d$ are not both $1$'' for all $c<d$ with $(x_c,x_d)=(1,0)$; with $x=(1,0)$ the rows $(1,0)$ and $(0,1)$ qualify and their maximum does not.
\end{proof}

\noindent Say that a column pair $c<d$ is \emph{mixed} in a block if some row of the block has entries $(1,0)$ and another has $(1,1)$ there. \lab{proved} If every copy of $P$ has row span at most $h$ and the retained blocks are separated by at least $h$ rows, a column pair is mixed in at most one block, since a row $(1,0)$ of a block and a row $(1,1)$ of a lower block form a copy of span larger than $h$.

\begin{proposition}[lock family]\lab{proved}\label{prop:lock}
Let $m$ be even, $k\ge1$, $r\ge k$. Columns, from left to right: $k$ columns $b^i_1,\dots,b^i_k$ for each $i\le m/2$, $k$ columns $a^j_1,\dots,a^j_k$ for each $j\le m/2$, then $c$, $d$, $e_1,\dots,e_k$. Block $B$: rows $x_i=\{b^i_1,\dots,b^i_k,c\}$, $i\le m/2$, above rows $y_j=\{a^j_1,\dots,a^j_k,c,d,e_1,\dots,e_k\}$, $j\le m/2$. Below $B$: for each $i$, $r$ rows equal to $\{b^i_1,\dots,b^i_k,c\}$, and for each $j$, $r$ rows equal to $\{a^j_1,\dots,a^j_k,c\}$. Then every copy of $P$ has both rows in $B$; $B$ has exactly $k+1$ mixed column pairs and the rows below $B$ have none; and $D\ge m(k+1)/4$.
\end{proposition}
\begin{proof}
Two rows not both in $B$ share either all the columns of the lower one or only $c$, which is the last column of the lower one. In $B$ the mixed pairs are $(c,d)$ and $(c,e_t)$. Let $N$ be $P$-free; for $i\le m/2$ let $\gamma(i)$ be the number of changes in $x_i$ and in its $r$ rows below, and $\gamma'(j)$ likewise for $y_j$. If $x_i$ loses $c$, either one of its $r$ rows below is untouched, and then $x_i$ must lose its $k$ columns $b$, or all of them changed: $\gamma(i)\ge k+1$. Likewise if $y_j$ loses $c$. If $x_i$ and $y_j$ both keep $c$, each of the $k+1$ columns $d,e_1,\dots,e_k$ must be added to $x_i$ or removed from $y_j$: $\gamma(i)+\gamma'(j)\ge k+1$. So for every pair $(i,j)$ one of the two is at least $(k+1)/2$; this holds for all $i$ or for all $j$.
\end{proof}

\noindent\lab{computed} Exact distance for $(m,k,r)=(4,2,2),\allowbreak(4,3,3),\allowbreak(6,3,3),\allowbreak(6,4,4),\allowbreak(4,6,6)$: $6,8,12,15,14$, that is $m(k+1)/2$ each time, against $m\sqrt{k+1}$ for the quantity $m\sqrt Q$. The family does not contradict a short-span estimate for $P$ (its distance is of the order of its side); it shows, as $k$ grows, that the cost of a block is not controlled by its mixed pairs alone; the lower bound comes from the compatibility of $B$ with the rows below it.

\section{Matrices of row span one}

\noindent The row span of a copy is, up to the factor $n$, the \emph{height} of a $2\times2$ submatrix considered by Alon and Ben-Eliezer \cite{AB}; their question about copies of large height concerns a pattern over four symbols and is different from the statements below. For the $2\times2$ identity, Lupini \cite{L} shows that any removal exponent is at least $3$; for $P$ the family of the next section gives $9/2$.

Say that a matrix has \emph{row span at most $h$} if every copy of $P$ uses two rows at distance at most $h$. Rows are written $x_1,\dots,x_n$ from top to bottom, $F_\Pi$ is the set of columns of index larger than $\Pi$ and $I_\Pi$ its complement. We write $x\,R\,y$ when a row $x$ placed above a row $y$ forms no copy with it, that is, when $x\cap y$ is a final segment of $y$.

\begin{lemma}[counting]\lab{proved}\label{lem:count}
In a matrix of row span one, every pair of columns carries at most one copy; an $n\times n$ matrix of row span one has at most $\binom n2$ copies. For row span at most $h$, every pair of columns carries at most $h^2$ copies.
\end{lemma}
\begin{proof}
If rows $(i,i+1)$ and $(j,j+1)$, $j>i$, both carry a copy on columns $c<d$, then $j=i+1$ is impossible (row $i+1$ would both contain and miss $d$), and $j\ge i+2$ gives a copy between rows $i$ and $j+1$. For span $h$: let $i_0$ be the first row with pattern $(1,0)$ on $(c,d)$ lying above a row with pattern $(1,1)$, and $j_1$ the last row with pattern $(1,1)$ lying below a row with pattern $(1,0)$; every copy has its top row in $[j_1-h,j_1)$ and its bottom row in $(i_0,i_0+h]$.
\end{proof}

\begin{corollary}\lab{proved}\label{cor:span}
If $P$ satisfies ``$D\ge\varepsilon n^2$ implies at least $c\,\varepsilon^{C}n^4$ copies'', then every $n\times n$ matrix of row span one satisfies $D\le C'n^{2-2/C}$. Conversely, a family of matrices of row span one with $D\ge n^{2-o(1)}$ would rule out a polynomial removal lemma for $P$.
\end{corollary}

\begin{proposition}[a single copy at linear distance]\lab{proved}\label{prop:onecopy}
Let $m\ge0$. Take four blocks $b,b'',a,a''$ of $m+1$ columns, followed by three columns $c<t<d$. Rows, from top to bottom: $m+1$ copies of $\{t\}$; $x=b\cup b''\cup\{c,t\}$; $y=a\cup a''\cup\{c,d\}$; then $m+1$ copies of each of $b\cup\{c\}$, $b''\cup\{t\}$, $a\cup\{c\}$, $a''\cup\{d\}$. This matrix, with $5m+7$ rows and $4m+7$ columns, contains exactly one copy of $P$, and $D\ge m+1$. Consequently any exponent $C$ in a polynomial removal lemma for $P$ satisfies $C\ge4$.
\end{proposition}
\begin{proof}
Two rows with disjoint supports, or the upper one containing the lower one, or whose only common column is the last column of the lower row, form no copy; this covers all pairs except $(x,y)$, whose only common column is $c$ and where $y$ has only $d$ above $c$. Suppose at most $m$ entries are changed and the result is $P$-free. In each of the five groups of $m+1$ equal rows one row is untouched, and in each block one column $\beta,\beta'',\alpha,\alpha''$ is untouched in all rows. Let $x',y'$ be the modified rows. Since $\beta\in x'$ and an untouched row $b\cup\{c\}$ lies below, $c\in x'$; likewise $t\in x'$, $c\in y'$, $d\in y'$. The pair $(x',y')$ has the common column $c$ and $d\in y'$, hence $d\in x'$. Then an untouched row $\{t\}$ above $x'$ gives a copy on $(t,d)$, a contradiction. Appending $m$ all-zero columns gives a square matrix of side $n=5m+7$ with the same single copy and the same distance (a zero column belongs to no copy, and a submatrix of a $P$-free matrix is $P$-free). With one copy and $\varepsilon\ge1/(7n)$, the inequality $1\ge c\,\varepsilon^{C}n^4$ for all such $n$ forces $C\ge4$.
\end{proof}

\noindent\lab{computed} For blocks and repetitions of size $1,\dots,5$: one copy, and exact distance $2,\dots,6$. The proposition is consistent with a bound of the form $D\le Cn\sqrt\tau$, where $\tau$ is the least number of entries meeting all copies (here $\tau=1$, and $D\le n$ trivially).

\begin{lemma}[splice]\lab{proved}\label{lem:splice}
Let $u,x,y$ be sets of columns and $\Pi$ a cut such that $x\cap I_\Pi$ is empty or has its last element in $y$. Put $s=(x\cap I_\Pi)\cup(y\cap F_\Pi)$. If $u\,R\,x$ and $u\,R\,y$, then $u\,R\,s$.
\end{lemma}
\begin{proof}
If $u$ misses $x\cap I_\Pi$, then $u\cap s=u\cap y\cap F_\Pi$, and the elements of $s$ above its least element belong to $y$, hence to $u$. Otherwise let $t$ be the least element of $u\cap x\cap I_\Pi$. All of $x$ above $t$ lies in $u$, in particular the last element $c^*$ of $x\cap I_\Pi$, which is in $y$; so all of $y$ above $c^*$ lies in $u$, and $y\cap F_\Pi\subseteq u$. Thus all of $s$ above $t$ lies in $u$.
\end{proof}

\begin{theorem}[two safe moves, bottom-up]\lab{proved}\label{thm:moves}
Let $M$ have row span one. Say that the state $\mathcal J(a)$ holds if every pair of rows $(t,s)$ with $s\ge t+2$ satisfies $x_t\,R\,x_s$, and every adjacent pair $(t,t+1)$ with $t\ge a+1$ does too. In the state $\mathcal J(a)$ put $U=x_a$, $W=x_{a+1}$ and consider:
\begin{itemize}
\item[(G1)] for a row $r\in\{a,a+1\}$ and a column $y$, delete $y$ from every row of the \emph{vertical closure} $\mathrm{Cl}(r,y)$, the smallest set $S\ni r$ such that $t\in S$, $s>t$, $y\in x_s$ and $x_t\cap x_s\cap I_{y-1}\ne\varnothing$ imply $s\in S$;
\item[(G2)] for a cut $\Pi$ such that $U\cap F_\Pi\subseteq W$ and $U\cap I_\Pi$ is empty or has its last element in $W$, replace $U$ by $U\cup(W\cap F_\Pi)$.
\end{itemize}
Both moves preserve $\mathcal J(a)$. Hence, starting from $M$ and treating the adjacent pairs from bottom to top, applying moves \textup{(G1)}, \textup{(G2)} to the pair $(a,a+1)$ until it forms no copy (which \textup{(G1)} alone always achieves), one obtains a $P$-free matrix; $D$ is at most the number of entries changed.
\end{theorem}
\begin{proof}
(G1) creates no copy in any matrix: a new copy on rows $t<s$ and columns $z<y'$ would have its zero entry $(t,y')$ among the deleted ones, so $y'=y$ and $t\in S$, with $y\in x_s$ kept and $z\in x_t\cap x_s$, $z<y$; then $s\in S$ and $y$ was deleted from $x_s$. (G2) changes row $a$ only. For $s\ge a+2$, both $U$ and $W$ are $R$-related to $x_s$ by $\mathcal J(a)$, every final segment $F_\Pi$ is, and the set of rows $x$ with $x\,R\,x_s$ is closed under union and intersection (Lemma~\ref{lem:lattice}); so $U\cup(W\cap F_\Pi)\,R\,x_s$. For $t\le a-2$, $x_t\,R\,U$ and $x_t\,R\,W$, and the hypothesis on $\Pi$ gives $U\cup(W\cap F_\Pi)=(U\cap I_\Pi)\cup(W\cap F_\Pi)$; Lemma~\ref{lem:splice} applies. The pairs $(a-1,a)$ and $(a,a+1)$ are not part of $\mathcal J(a)$. Once the pair $(a,a+1)$ forms no copy, $\mathcal J(a-1)$ holds. Finally, let $c$ be the least column of $U\cap W$ having a column of $W\setminus U$ to its right; (G1) applied to $r=a+1$ and $y=c$ decreases the number of copies of the pair.
\end{proof}

\noindent\lab{computed} Random moves on $222\,026$ matrices of row span one (sides $4$ to $10$; $584\,501$ moves (G1) and $97\,260$ moves (G2)): the state $\mathcal J$ is never violated and the output is always $P$-free. The file \texttt{verif\_portee1.py} repeats this test and checks Lemmas~\ref{lem:count} and~\ref{lem:splice} and Proposition~\ref{prop:onecopy}. \lab{open} A bound $D\le Cn^{2-\alpha}$ for all matrices of row span one. By Corollary~\ref{cor:span} it is necessary for a polynomial removal lemma for $P$.

\section{A span-one family at distance $n^{4/3}$}

Throughout this section a \emph{conflict} is a pair of adjacent rows carrying a copy of $P$. Fix integers $q\ge2$ and $s,p\ge1$, and let $i,j,l$ range over $\{0,\dots,q-1\}$.

\paragraph{Columns,} from left to right: groups $\xi_{i,l}$ ($p$ columns each); then groups $\lambda_{j,l}$ ($p$ columns each); then, for $i=0,\dots,q-1$: the groups $\mu_{i,l}$ ($p$ columns each, $l=0,\dots,q-1$), followed, for $j=0,\dots,q-1$, by the block $\mathrm{Bl}_{ij}$ made of the single columns $c_{ij0},\dots,c_{ij,q-1}$, a group $B_{ij}$ of $p$ columns, and the single columns $e_{ij0},\dots,e_{ij,q-1}$. Let $Q_{ij}$ be the set of all columns to the right of $\mathrm{Bl}_{ij}$, and $F_i$ the set of all columns to the right of $\mathrm{Bl}_{i,q-1}$.

\paragraph{Rows,} from top to bottom. For $i=0,\dots,q-1$: for $j=0,\dots,q-1$, first $s$ rows $V_{ij}=B_{ij}\cup Q_{ij}$, then for $l=0,\dots,q-1$ the two rows
\begin{gather*}U_{ijl}=\xi_{i,l}\cup\{c_{ij'l}:j'\le j\}\cup B_{ij}\cup Q_{ij},\\
W_{ijl}=\lambda_{j,l}\cup\{c_{i'jl}:i'<i\}\cup\mu_{i,l}\cup\{e_{ij'l}:j'<j\}\cup\{c_{ijl},e_{ijl}\}\cup Q_{ij};\end{gather*}
once this is done for all $j$ (the rows attached to a pair $(i,j)$ form the \emph{bouquet} $(i,j)$; bouquets are ordered lexicographically), for each $l$, $s$ rows $K_{i,l}=\xi_{i,l}\cup\{c_{ijl}\}_j\cup F_i$. At the bottom: for each $(j,l)$, $s$ rows $J_{j,l}=\lambda_{j,l}\cup\{c_{ijl}\}_i$, then for each $(i,l)$, $s$ rows $R_{i,l}=\mu_{i,l}\cup\{e_{ijl}\}_j$. Call this matrix $M(q,s,p)$; it has $2q^3+4q^2s$ rows and $2q^3+4q^2p$ columns.

\begin{proposition}\lab{proved}\label{prop:cubeclass}
In $M(q,s,p)$ every pair of rows is $P$-free except the $q^3$ adjacent pairs $(U_{ijl},W_{ijl})$, each of which carries exactly one copy, namely on columns $(c_{ijl},e_{ijl})$. Hence $M(q,s,p)$ has row span one and exactly $q^3$ copies of $P$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:basic}, a row $x$ above a row $y$ forms a $P$-free pair if and only if $x\cap y$ is a final segment of $y$. If $x=H\cup F$ with $F$ a final segment of the column set and $H$ to the left of $F$, then $y\cap F$ is a final segment of $y$, so the pair is $P$-free as soon as $H\cap y=\varnothing$, or $x$ contains every element of $y$ to the right of $\min(H\cap y)$. The rows $V_{ij},U_{ijl},W_{ijl}$ have this form with $F=Q_{ij}$, and $K_{i,l}$ with $F=F_i$.

(A) \emph{$x$ in bouquet $(i,j)$, $y$ in a later bouquet $(a,b)$.} The head $B_{ij}$ of $V_{ij}$ meets no such $y$. The head of $U_{ijl'}$ meets $U_{abl}$ only if $a=i$, $l'=l$, and then $U_{ijl}\supseteq U_{ibl}$; it meets $W_{abl}$ only in $c_{ibl}$, when $l'=l$, $a>i$, $b\le j$, and the elements of $W_{abl}$ to the right of $c_{ibl}$ lie in $F_i\subseteq Q_{ij}$. The head of $W_{ijl'}$ meets $U_{abl}$ only in $c_{ijl}$, when $a=i$, $l'=l$, and the elements of $U_{ibl}$ to the right of $c_{ijl}$ lie in $Q_{ij}$; it meets $W_{abl}$ in two cases: if $b=j$, $l'=l$, then $W_{ijl}\supseteq W_{ajl}$; if $a=i$, $l'=l$, the least common element lies in $\mu_{i,l}$ and all elements of $W_{ibl}$ to its right ($\mu_{i,l}$, $e_{ib'l}$ for $b'<b$, $c_{ibl}$, $e_{ibl}$, $Q_{ib}$) belong to $W_{ijl}$.

(B) \emph{Same bouquet.} $V_{ij}\cap U_{ijl}=B_{ij}\cup Q_{ij}$, $V_{ij}\cap W_{ijl}=Q_{ij}$; for $l<l'$, $U_{ijl}\cap U_{ijl'}=B_{ij}\cup Q_{ij}$ and the three other intersections equal $Q_{ij}$: all final segments. Finally $U_{ijl}\cap W_{ijl}=\{c_{ijl}\}\cup Q_{ij}$ and the only element of $W_{ijl}\setminus U_{ijl}$ to the right of $c_{ijl}$ is $e_{ijl}$: exactly one copy.

(C) \emph{$x$ in bouquet $(i,j)$, $y=K_{a,l}$, $a\ge i$.} If $a>i$, $x\cap y=y\setminus\xi_{a,l}$. If $a=i$, $x\cap y$ is $\{c_{ibl}\}_{b>j}\cup F_i$, enlarged to $y$ if $x=U_{ijl}$ and by $c_{ijl}$ if $x=W_{ijl}$.

(D) \emph{$x=K_{i,l}$, $y$ below.} For $y$ in a bouquet $(a,b)$ with $a>i$, the head $\xi_{i,l}\cup\{c_{ibl}\}_b$ meets only $W_{abl}$, in $c_{ibl}$, and the elements of $W_{abl}$ to its right lie in $F_i$. Moreover $K_{i,l}\cap K_{a,l'}=K_{a,l'}\setminus\xi_{a,l'}$ for $a>i$ and $K_{i,l}\cap K_{i,l'}=F_i$ for $l\ne l'$.

(E) \emph{$y=J_{b,l}$.} For $x$ in a bouquet or $x=K_{i,l'}$, $x\cap y$ is $y$ itself (if $x=W_{ibl}$) or of the form $\{c_{abl}:a\ge a_0\}$. (F) \emph{$y=R_{a,l}$.} $x\cap y$ is $y$ itself, or $\{e_{abl}:b>j\}$, or empty. Rows of type $J$ and $R$ are pairwise disjoint or equal.
\end{proof}

\begin{lemma}[rectangles]\lab{proved}\label{lem:rect}
Let $R_1,\dots,R_m$ be rectangles $R_t=Z_t\times\Lambda_t$ in a grid, and let $\varepsilon_t$ be the number of $t'<t$ with $R_{t'}\cap R_t\ne\varnothing$. Then $\bigl|\bigcup_tR_t\bigr|\ge\sum_t\bigl(\min(|Z_t|,|\Lambda_t|)-\varepsilon_t\bigr)^+$.
\end{lemma}
\begin{proof}
Choose successively $D_t\subseteq R_t$ consisting of $(\min(|Z_t|,|\Lambda_t|)-\varepsilon_t)^+$ cells, no two in a common row or column, disjoint from the earlier $D_{t'}$. This is possible: the cells already chosen inside $R_t$ come from at most $\varepsilon_t$ rectangles, each contributing a matching; in the complete bipartite graph $Z_t\times\Lambda_t$ with $\varepsilon_t$ matchings removed, every vertex of the smaller side keeps at least $\max(|Z_t|,|\Lambda_t|)-\varepsilon_t\ge\min(|Z_t|,|\Lambda_t|)-\varepsilon_t$ neighbours; so any $\min(|Z_t|,|\Lambda_t|)-\varepsilon_t$ vertices of the smaller side satisfy Hall's condition and can be matched.
\end{proof}

\begin{theorem}\lab{proved}\label{thm:cube}
Every $P$-free matrix differs from $M(q,s,p)$ in at least $q^3\,(1+\min(s,p))$ entries.
\end{theorem}
\begin{proof}
Let $N$ be $P$-free and $\Delta$ the set of entries where $N\ne M$. For each conflict $k=(i,j,l)$, with rows $U=U_{ijl}$, $W=W_{ijl}$ and columns $c=c_{ijl}<e=e_{ijl}$, one of the four entries of the copy has changed; fix one. This gives $k$ a \emph{type}, and with it a \emph{class} of $q$ conflicts, a group of $s$ blocking rows, a target column $y\in\{c,e\}$, a row $x\in\{U,W\}$, a group $G$ of $p$ link columns and, for each earlier conflict $k''$ of the class, a \emph{bonus entry}:
\begin{center}\begin{tabular}{lllllll}
type & changed entry & class & blocking rows & $y$ & $G$ & bonus entry for $k''$\\\hline
A & $N(W,c)=0$ & $i$ varies & $J_{j,l}$ & $c$ & $\lambda_{j,l}$ & $(W,c_{i''jl})$, $i''<i$\\
K & $N(U,c)=0$ & $j$ varies & $K_{i,l}$ & $c$ & $\xi_{i,l}$ & $(U,c_{ij''l})$, $j''<j$\\
R & $N(W,e)=0$ & $j$ varies & $R_{i,l}$ & $e$ & $\mu_{i,l}$ & $(W,e_{ij''l})$, $j''<j$\\
V & $N(U,e)=1$ & $l$ varies & $V_{ij}$ & $e$ & $B_{ij}$ & $(U_{ijl''},e)$, $l''<l$
\end{tabular}\end{center}
Let $Z_k$ be the set of blocking rows $z$ of $k$ with $(z,y)\notin\Delta$, $a_k=s-|Z_k|$, $\Lambda_k$ the set of $g\in G$ with $(x,g)\notin\Delta$, $b_k=p-|\Lambda_k|$, and $R_k=Z_k\times\Lambda_k$, a rectangle of the \emph{block} (blocking rows) $\times G$.

(i) $R_k\subseteq\Delta$. For $z\in Z_k$, $g\in\Lambda_k$, if $(z,g)\notin\Delta$ then rows $x,z$ and columns $g<y$ carry a copy in $N$: $(W,z;g,c)$ for type A, $(U,z;g,c)$ for K, $(W,z;g,e)$ for R, $(z,U;g,e)$ for V. (In $M$ the blocking rows and the row $x$ contain $G$, which lies to the left of $y$; the blocking rows contain $y$ for types A, K, R and do not contain it for type V.)

(ii) Bonus. Let $k''$ precede $k$ in the same class and type, with $R_{k''}\cap R_k\ne\varnothing$. Then the bonus entry of $k$ for $k''$ lies in $\Delta$. For types A, K, R there is $z\in Z_{k''}\cap Z_k$, so $N(z,y'')=N(z,y)=1$; the column $y''$ is to the left of $y$ and $M(x,y'')=1$; if $N(x,y'')=1$ then $(x,z;y'',y)$ is a copy. For type V there is $g\in\Lambda_{k''}\cap\Lambda_k$, so $N(U_{ijl''},g)=N(U,g)=1$ and $N(U,e)=1$; if $N(U_{ijl''},e)=0$ then $(U_{ijl''},U;g,e)$ is a copy.

(iii) Distinct entries. Assign to $k$: the changed entry of its copy; the $a_k$ entries $(z,y)$, $z\notin Z_k$; the $b_k$ entries $(x,g)$, $g\notin\Lambda_k$; and its bonus entries lying in $\Delta$. No entry is assigned to two conflicts: entries in a row $U$ or $W$ are assigned to the conflict of that row only, except the bonus entries of type V, which lie in the column $e$ of the conflict receiving them and outside the columns used by the conflict of their row; entries in blocking rows lie in the column $c$ or $e$ of the conflict receiving them. The blocks are pairwise disjoint and disjoint from all these entries.

(iv) Count. Fix a type and a class and list its conflicts of that type in order. By (ii), $k$ receives at least $\varepsilon_k$ bonus entries, $\varepsilon_k$ being the number of earlier rectangles meeting $R_k$. By (i) and Lemma~\ref{lem:rect}, the block contains at least $\sum_k(\min(s-a_k,p-b_k)-\varepsilon_k)^+$ entries of $\Delta$. The number of entries of $\Delta$ counted is thus at least
\[\sum_k\Bigl(1+a_k+b_k+\varepsilon_k+\bigl(\min(s-a_k,p-b_k)-\varepsilon_k\bigr)^+\Bigr)\ \ge\ \sum_k\bigl(1+\min(s+b_k,p+a_k)\bigr)\ \ge\ \sum_k\bigl(1+\min(s,p)\bigr).\]
Summing over types and classes gives $|\Delta|\ge q^3(1+\min(s,p))$.
\end{proof}

\begin{proposition}\lab{proved}\label{prop:cubeupper}
For all $q\ge2$ and $s,p\ge1$, replacing every row $U_{ijl}$ by $U'_{ijl}=(U_{ijl}\setminus B_{ij})\cup\{e_{ijl}\}$ yields a $P$-free matrix; hence the distance of $M(q,s,p)$ to $P$-freeness is at most $q^3(p+1)$. With Theorem~\ref{thm:cube}: for $p\le s$ this distance equals $q^3(p+1)$; in particular $M(q,q,q)$, a square matrix of side $n=6q^3$ with $n/6$ copies of $P$ on disjoint pairs of adjacent rows, is at distance exactly $q^4+q^3=(n/6)^{4/3}+n/6$.
\end{proposition}
\begin{proof}
$U'_{ijl}=H'\cup Q_{ij}$ with $H'=\xi_{i,l}\cup\{c_{ij'l}\}_{j'\le j}\cup\{e_{ijl}\}$, and we use the principle and the cases of the proof of Proposition~\ref{prop:cubeclass}. Pairs without a row of type $U$ are unchanged. In the same bouquet, $U'_{ijl}\cap W_{ijl}=\{c_{ijl},e_{ijl}\}\cup Q_{ij}$ is a final segment of $W_{ijl}$, $V_{ij}\cap U'_{ijl}=Q_{ij}$, and for $l\ne l'$ the intersections of $U'_{ijl}$ with $U'_{ijl'}$ and $W_{ijl'}$ equal $Q_{ij}$. If $x$ lies in an earlier bouquet and $y=U'_{abl}$, then $x\supseteq Q_{ij}\ni e_{abl}$ and the head of $x$ meets $y$ as in case (A). If $x=U'_{ijl}$ and $y$ lies in a later bouquet $(a,b)$, then $H'$ meets $U'_{abl'}$ and $W_{abl'}$ as in case (A), and in addition meets $W_{ibl}$ ($b>j$) in $e_{ijl}$; this is then the least common element, and the elements of $W_{ibl}$ to its right lie in $Q_{ij}$. For $y=K_{a,l'}$ or $J_{b,l'}$ nothing changes, since $e_{ijl}$ belongs to none of these rows outside $F_i$. For $y=R_{a,l'}$, $x\cap y$ is $y$ if $a>i$, empty if $a<i$, and $\{e_{ibl'}:b>j\}$, together with $e_{ijl}$ when $l'=l$, if $a=i$. Finally $K_{i,l'}\cap U'_{abl}=U'_{abl}\setminus\xi_{a,l}$ for $a>i$. The cost is $p+1$ per conflict.
\end{proof}

\begin{corollary}\lab{proved}
For matrices of row span one, the distance to $P$-freeness is not bounded by $C\,(S+n)$, where $S$ is the sum over adjacent pairs of rows of the distance of the pair: for $M(q,q,q)$, $S=n/6$. With $n/6$ copies at distance $(n/6)^{4/3}+n/6$, any removal exponent for $P$ is at least $9/2$.
\end{corollary}

\noindent\lab{computed} Exact distances obtained with a constraint solver (optimality proved) agree with the formula for $(q,s,p)=(2,1,1),\allowbreak(2,2,2),\allowbreak(2,3,3),\allowbreak(3,1,1),\allowbreak(3,2,2),\allowbreak(3,3,3),\allowbreak(4,1,1),\allowbreak(2,3,1),\allowbreak(2,3,2),\allowbreak(3,3,1)$; for $p>s$ the two bounds differ and the solver gives $25,17,62,17$ for $(2,2,3),\allowbreak(2,1,3),\allowbreak(3,1,2),\allowbreak(2,1,4)$. The ancillary script \texttt{verif\_cube.py} (plain Python) rebuilds $M(q,s,s)$ for six sizes up to side $882$ and checks Proposition~\ref{prop:cubeclass}, the entries used in the proof of Theorem~\ref{thm:cube}, and the repair of Proposition~\ref{prop:cubeupper}. The same construction can be carried out for more general incidence patterns between conflicts and blocks (rows of bouquets in which the classes of type $K$ are confined to one row and the classes of type $J$ meet each row at most once); this extension is not written out here. For $135\,421$ random patterns of this kind the matrix has row span one and the analogous repair is $P$-free, of cost (number of conflicts)$\times(p+1)$. \lab{open} Whether $D\le C\,n\sqrt m$ holds for span-one matrices with $m$ conflicts carrying one copy each; the family above gives $n\,m^{1/3}/6$.

\section{Open questions}

\begin{enumerate}
\item \lab{open} Does $P$ admit a polynomial removal lemma? A literature search on 20 November 2026 (arXiv, Zenodo, public repositories and the public race board for this problem) found the obstructions of \cite{O,W,S} for larger patterns and the positive result \cite{L} for the identity, and nothing on $P$.
\item \lab{open} Extend Theorem~\ref{thm:glue} to two interleaved $P$-free parts, or to $m$ interleaved staircase classes with a bound polynomial in $m$.
\item \lab{open} Extend Theorem~\ref{thm:two} to three classes.
\item \lab{open} Prove $D\le Cn^{2-\alpha}$ for matrices of row span one.
\item \lab{open} Close the gap between the orders $n^{4/3}$ and $n^{3/2}$ for two $P$-free intervals with $K=1$.
\end{enumerate}

\paragraph{Ancillary files.} Three plain Python scripts, with fixed parameters and no external module: \texttt{verif\_corner\_note.py} (Lemmas~\ref{lem:cut} and~\ref{lem:thr}, Theorems~\ref{thm:glue} and~\ref{thm:two}, and the families of Propositions~\ref{prop:chain}, \ref{prop:windows} and~\ref{prop:lock}, on random and small instances), \texttt{verif\_portee1.py} (the section on row span one) and \texttt{verif\_cube.py} (the family $M(q,s,p)$). The first two print their messages in French. They test the statements on finitely many instances and are not part of the proofs.

\paragraph{Acknowledgement.} This note was prepared with the assistance of Claude (Anthropic).

\end{document}